\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153952}
\definecolor{accent}{HTML}{00695F}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=ink,citecolor=accent,
pdftitle={Indexed Base-1000 Notation for Exact Decimals},pdfauthor={Ivan Bešević}}
\newtheorem{proposition}{Proposition}
\newtheorem{theorem}[proposition]{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[proposition]{Definition}
\newtheorem{example}[proposition]{Example}
\newcommand{\D}{\mathcal D}
\newcommand{\Tau}{\mathrm{Tau}_{0}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\Z}{\mathbb Z}

\begin{document}
\thispagestyle{plain}
{\color{accent}\small APPLIED MATHEMATICS \quad / \quad PREPRINT \hfill 12 DECEMBER 2026}
\par\medskip
{\color{ink}\raggedright\huge\bfseries Indexed Base-1000 Notation\\for Exact Decimals\par}
{\Large Sparse blocks, transcription checks and unit grids\par}
\medskip
\textbf{Ivan Bešević} \quad Independent researcher \quad
\href{https://orcid.org/0009-0004-4124-1465}{ORCID 0009-0004-4124-1465}
\begin{abstract}
We specify a decimal interchange format in which each nonzero group of
three digits carries an explicit signed exponent divisible by three.
Every displayed block has width three, including the leading block.
We prove uniqueness for terminating decimals and give truncation bounds
for real inputs. An equivalent engineering string supports compact display.
For a window of thirteen block positions, we show that 1003 is the smallest
modulus coprime to 1000 for which the positional residue detects every
single block substitution and every exchange of unequal blocks. We also
derive exact compatibility conditions for a conventional solar-year duration
and for integer satoshi amounts. These examples separate representability
from measurement resolution and settlement rules. An executable reference
implementation checks arithmetic, parsing and error cases. Whether explicit
labels reduce human transcription errors remains an empirical question.
\end{abstract}

\section{Introduction}

The string \code{1,234} can denote either 1234 or 1234 thousandths.
Even after resolving punctuation, the English and French word
\emph{trillion} can refer to values differing by a factor of one million
\cite{scales}. Both the point and the comma are permitted as decimal
markers in international metrological practice \cite{marker}. A data
exchange therefore needs an explicit convention.

We study a representation with two readings. In the first, the terms of
\code{012E+0 008E-3 405E-6} denote twelve units, eight thousandths and
405 millionths. Exponents bind locally, and a single initial sign binds
globally. In the second, \code{12.008405E+0} is the unique compact rendering
of the same value. Only the first syntax dispenses entirely with a radix
mark. Neither syntax requires a natural-language name for a large number.

\subsection*{Related work and historical context}
The construction combines familiar positional numeration, engineering
notation and decimal grouping. For example, PostgreSQL stores groups
of four decimal digits for its numeric type \cite{postgres}, and Java's
\code{BigDecimal} pairs an integer with a scale and provides engineering
formatting \cite{java}. SI prefixes supply a related vocabulary for powers
of ten \cite{si}. Error-detecting check characters have a separate
standardization history \cite{checks}. We make no priority claim for
radix arithmetic, engineering notation or residue codes.

\subsection*{Scope}
Our contribution is a precise profile with a finite-window error guarantee
and two unit-grid tests. An exact decimal parser is essential. For example,
binary floating-point generally rounds $1/10$ at input \cite{binary}.
Changing the printed label after that conversion cannot restore the source
decimal. We distinguish a value, a unit, an admissible grid and uncertainty.
The last three cannot in general be inferred from the value alone.
\clearpage
\section{Mathematical formulation}
Set $B=1000$ and let $\D=\Z[1/10]=\{a10^{-p}:a\in\Z,\ p\in\Z_{\ge0}\}$.
Use a fixed reference unit outside the numerical encoding.

\begin{definition}[Canonical record]
A nonzero record is a sign $\sigma\in\{-1,1\}$ and a nonempty finite list
$((c_1,k_1),\ldots,(c_r,k_r))$ with $1\le c_i<B$, $c_i\in\Z$ and
$k_1>\cdots>k_r$ in $\Z$. Its value is
$\sigma\sum_{i=1}^{r} c_i B^{k_i}$. The empty list has positive sign
and value zero. Write $a_k$ for the coefficient at index $k$, taking
$a_k=0$ at every omitted position. The decimal digits
$(\lfloor c/100\rfloor,\lfloor c/10\rfloor\bmod10,c\bmod10)$
give a fixed-width field. Its inverse maps $(h,t,u)$ to $100h+10t+u$.
\end{definition}

\begin{proposition}[Finite representation]
Evaluation is a bijection from canonical records to $\D$.
A reduced rational $a/b$ with $b>0$ has such a record exactly when
$b=2^u5^v$ for nonnegative integers $u,v$.
\end{proposition}
\begin{proof}
Every term is a terminating decimal. Conversely for $x=a10^{-p}\ne0$ take
$m=\lceil p/3\rceil$. Then $B^m|x|=|a|10^{3m-p}$ is an integer.
Repeated Euclidean division by $B$ gives its digits, whose indices we
decrease by $m$. Delete zero digits and restore the sign. If two records
agree in value, their signs agree. A common shift makes both magnitudes
integers. Reduction modulo $B$ fixes the lowest digit, including a possible
zero. Subtraction and division by $B$ give equality at every higher
position by induction. Finally, $b$ divides a power of ten exactly when
it has no other prime factors.
\end{proof}

\begin{proposition}[Real inputs and a canonical tail]
For $x\ge0$ define
\[
 a_k=\lfloor xB^{-k}\rfloor-B\lfloor xB^{-k-1}\rfloor,\qquad
 L_j(x)=B^j\lfloor xB^{-j}\rfloor .
\]
Then $0\le a_k<B$, only finitely many positive indices are nonzero, and
\[
 x=\sum_{k\in\Z}a_k B^k,\qquad
 \sum_{k\ge j}a_k B^k=L_j(x),\qquad 0\le x-L_j(x)<B^j.
\]
This is the unique expansion without an eventually all-999 tail towards
negative infinity.
\end{proposition}
\begin{proof}
The digits are Euclidean remainders. The sum telescopes from $j$ up to
any index above the leading digit. The floor bound gives convergence as
$j\to-\infty$. A tail below $j$ has value at most
$999\sum_{k<j}B^k=B^j$, with equality only if all its digits are 999.
The strict floor bound rules out that case. Conversely every expansion
without such a tail has the same floors and therefore the same digits.
\end{proof}

\begin{example}
$1/3=\sum_{j\ge1}333B^{-j}$, while $1$ uses a single unit block rather
than $\sum_{j\ge1}999B^{-j}$. With a sign, truncation acts on the
magnitude and hence rounds towards zero. Each real has an expansion,
but an arbitrary real need not admit an algorithm producing its digits.
\end{example}

\begin{proposition}[Unit conversion on an integer grid]
Let one target unit equal $p/q$ source units in lowest terms, with
$p,q>0$. Write $p=2^\alpha 5^\beta h$, where $\gcd(h,10)=1$.
An integer count $n$ of source units has a finite target record exactly
when $h\mid n$.
\end{proposition}
\begin{proof}
Conversion gives $nq/p$. Since $p$ and $q$ are coprime, the reduced
denominator is $p/\gcd(p,n)$. Its factors other than two and five
disappear precisely when $h$ divides $n$.
\end{proof}
\clearpage
\section{Syntax and exact integer arithmetic}
\subsection{Two distinct interchange formats}
The following EBNF uses ASCII literals. Braces denote repetition, square
brackets optional material, and \code{space} exactly one ASCII space.
\begin{verbatim}
digit   = "0" | nz ;
nz      = "1" | "2" | "3" | "4" | "5" | "6" | "7" | "8" | "9" ;
head    = nz, [digit], [digit] ;
coeff   = digit, digit, digit ;
exp     = "+0" | ("+" | "-"), nz, {digit} ;
block   = coeff, "E", exp ;
space   = " " ;
indexed = "000E+0" | ["-"], block, {space, block} ;
compact = "0E+0" | ["-"], head, [".", {digit}, nz], "E", exp ;
\end{verbatim}
All exponents must be multiples of three. Indexed exponents strictly
decrease. Each written block has exactly three digits, even the first.
Pad on the left, so 8 becomes \code{008} and 12 becomes \code{012}.
Exclude \code{000} except for zero itself, \code{000E+0}. A leading minus
applies to the whole record. Signed zero is excluded.

For nonzero values, strip leading zeros from the first block, keep its exponent,
pad every lower coefficient to three digits including omitted positions,
append these groups after a point, then remove trailing fractional zeros
and any empty point. Conversely, split fractional digits into triples,
pad the last to the right and the integer part to the left, then omit zero groups. These inverse
rules establish lossless conversion of values. Original precision such as
the last zero of \code{0.042750} must be recorded separately.

\begin{center}\small
\begin{tabular}{lll}\toprule
Decimal input & Indexed & Compact\\\midrule
\code{45280912}&\code{045E+6 280E+3 912E+0}&\code{45.280912E+6}\\
\code{0.042750}&\code{042E-3 750E-6}&\code{42.75E-3}\\
\code{12.008405}&\code{012E+0 008E-3 405E-6}&\code{12.008405E+0}\\
\code{0.000000315}&\code{315E-9}&\code{315E-9}\\
\code{-1000.000001}&\code{-001E+3 001E-6}&\code{-1.000000001E+3}\\
\bottomrule\end{tabular}
\end{center}
For human display one may write $045\,\mathrm{M}\mid280\,\mathrm{k}\mid
912\,\mathrm{U}$ with a separate unit field. The bar separates additive
blocks. The local tag U means $10^0$. These tags are not stand-alone
SI units. Lowercase k avoids confusion with kelvin.

\subsection{Column normalization}
For signed input coefficients $a_i,b_i$ select raw columns
$t_k=a_k\pm b_k$, $t_k=s a_k$ for integer $s$, or
$t_k=\sum_{i+j=k}a_i b_j$. Starting with zero carry at the lowest column,
compute $q_{k+1}=\lfloor(t_k+q_k)/B\rfloor$ and
$d_k=t_k+q_k-Bq_{k+1}$. Each step preserves value, as the carry is
transferred to weight $B^{k+1}$. At the highest column, a negative carry
means the total is negative since the lower digits sum to less than the
next weight. Restart with $-t_k$ and emit a global minus. Otherwise
expand the final carry and omit zeros. This also handles a decimal scalar
by convolution. Division requires the reduced-denominator test of Section 2.

\begin{example}
$999.999+0.001=1000$ propagates two carries. Subtracting $0.001$
from one unit gives 999 thousandths by borrowing one unit.
Multiplying two blocks $750B^{-1}$ and $004B^0$ gives the raw column
$3000B^{-1}$, normalized to three units. Multiplication by $B^r$ simply
adds $r$ to every index.
\end{example}
\clearpage
\section{Computational properties and a transcription check}
For $r$ and $s$ nonzero input blocks, forming a product by direct
convolution costs $rs$ integer products and accumulations. For a span of
$W$ positions, dense normalization scans $W$ columns plus any extra
carry digits, with at most one sign restart. These are counts of arithmetic
operations. They exclude the bit cost of large intermediate integers.
For magnitudes, one raw product column is bounded by
$999^2\min(r,s)$. No universal storage advantage follows from sparsity.
Indeed $B^h-1$ requires $h$ nonzero output blocks for two one-block inputs.
Implementations should cap exponent range, input length and work before
materializing a dense expansion.

\subsection{An optional check for indexed magnitudes}
Fix a window of $w+1$ consecutive indices, including positions whose
implicit coefficient is zero. Keep the sign, unit, window and check field
fixed. For $m\ge2$ relatively prime to $B$ store
\[
 R_m(a)=\left(\sum_k a_k B^k\right)\bmod m,\qquad
 B^{-1}\text{ denotes the modular inverse of }B .
\]
This test is applied after syntax validation. It covers the replacement
of one digit, deletion of one block or insertion into a gap, and exchanges
of two unequal digits, including moving one block into a gap.

\begin{theorem}[Sharp criterion for positional residues]
All these errors are detected exactly when
\[
 m\ge1000 \quad\text{and}\quad
 \frac{m}{\gcd(m,1000^d-1)}\ge1000
 \quad(1\le d\le w).
\]
For $k=-6,\ldots,6$, the least admissible modulus is $1003$.
\end{theorem}
\begin{proof}
A substitution changes the residue by $\Delta B^i$, with
$1\le|\Delta|\le999$. Cancellation occurs exactly when $m$ divides
$\Delta$. For an exchange the change up to sign is
$\Delta B^i(B^d-1)$. Since $B^i$ is invertible, cancellation is equivalent
to divisibility of $\Delta$ by $m/\gcd(m,B^d-1)$. Every positive
difference up to 999 occurs, by exchanging that digit with zero.

The first candidate above 999 coprime to 1000 is 1001. It fails at
$d=2$ since $1000\equiv-1\pmod{1001}$. The next candidate is
$1003=17\cdot59$. Here $1000\equiv-3$ modulo both primes. Modulo 17
its eighth power is $-1$, giving order 16. Modulo 59 its powers for
$d=1,\ldots,12$ are
$56,9,32,22,52,21,55,12,23,49,30,28$, none equal to one.
Thus all twelve greatest common divisors equal one.
\end{proof}
For instance \code{012E+0 008E-3 405E-6} has check 723.
The bound is local. At distance 16, exchanging 59 and zero can preserve
the residue because $17$ divides $1000^{16}-1$. The check does not
authenticate data, protect metadata, or detect all simultaneous errors.
Minimality is restricted to this positional family of moduli.

\subsection{Choosing a larger window}
For a prime modulus $p>999$ coprime to $B$, the criterion reduces to
$w<\operatorname{ord}_p(B)$. For instance 1009 is prime by trial
division through 31. Modulo 1009, the powers of $B$ at exponents
$84,42,28,12$ are respectively $1,1008,634,394$. The last three
exponents are 84 divided by each of its distinct prime divisors.
Thus the order is 84. This option covers 84 consecutive positions,
but positions 84 apart have identical weights.
\clearpage
\section{Solar Tau and the reference table}
The tropical year is approximately 365.2422 days \cite{year}. For
reproducibility we propose a fixed duration inspired by this approximation,
\[
 1\,\Tau:=365.2422\times86400\ \mathrm{s}
 =31\,556\,926.08\ \mathrm{s}
 =\frac{788\,923\,152}{25}\ \mathrm{s}.
\]
The subscript distinguishes the convention from a measured astronomical
interval. We omit it in display tags below. This is a duration scale, not
an epoch or a calendar. A model tied to the actual Sun would require a
specified astronomical definition, epoch, time scale and uncertainty.

\begin{center}
\small
\begin{tabular}{rllllll}\toprule
$k$ & Factor & Indexed & SI prefix & US short & FR long & Duration in seconds\\
\midrule
6 &$10^{18}$&\code{001E+18}&exa E&quintillion&trillion&$3.155692608\,10^{25}$\\
5 &$10^{15}$&\code{001E+15}&peta P&quadrillion&billiard&$3.155692608\,10^{22}$\\
4 &$10^{12}$&\code{001E+12}&tera T&trillion&billion&$3.155692608\,10^{19}$\\
3 &$10^{9}$&\code{001E+9}&giga G&billion&milliard&$3.155692608\,10^{16}$\\
2 &$10^{6}$&\code{001E+6}&mega M&million&million&$3.155692608\,10^{13}$\\
1 &$10^{3}$&\code{001E+3}&kilo k&thousand&mille&$3.155692608\,10^{10}$\\
0 &$10^{0}$&\code{001E+0}&none&one&unité&$3.155692608\,10^{7}$\\
$-1$ &$10^{-3}$&\code{001E-3}&milli m&1/thousand&1/mille&$3.155692608\,10^{4}$\\
$-2$ &$10^{-6}$&\code{001E-6}&micro $\mu$&1/million&1/million&$3.155692608\,10^{1}$\\
$-3$ &$10^{-9}$&\code{001E-9}&nano n&1/billion&1/milliard&$3.155692608\,10^{-2}$\\
$-4$ &$10^{-12}$&\code{001E-12}&pico p&1/trillion&1/billion&$3.155692608\,10^{-5}$\\
$-5$ &$10^{-15}$&\code{001E-15}&femto f&1/quadrillion&1/billiard&$3.155692608\,10^{-8}$\\
$-6$ &$10^{-18}$&\code{001E-18}&atto a&1/quintillion&1/trillion&$3.155692608\,10^{-11}$\\
\bottomrule\end{tabular}
\end{center}
Here 1/name denotes a reciprocal. Prefixes are shown for comparison
\cite{si}. These labels do not confer SI status on Tau.

\subsection{Intermediate levels and quantization}
The intermediate factors $10^{-1},10^{-2},10^{-4},10^{-5}$ are
$100$ mTau, $010$ mTau, $100$ microTau and $010$ microTau.
They last 36.52422 days, 3.652422 days, 3155.692608 seconds
and 315.5692608 seconds respectively. One mTau lasts
8 h 45 min 56.92608 s. A microTau lasts exactly 31.55692608 s
in this convention. The 0.03155692608 s level is one nanoTau.

For grid spacing $q>0$ let $N$ be the nearest integer to $t/q$,
breaking ties towards even integers. The signed error $Nq-t$ lies
in $[-q/2,q/2]$. At microTau resolution the results are
\begin{center}
\begin{tabular}{r r l r}\toprule
Input (s)& Count & Display & Error (s)\\\midrule
6000 &190&$190\,\mu\mathrm{Tau}$&$-4.1840448$\\
90000&2852&$002\,\mathrm{mTau}\mid852\,\mu\mathrm{Tau}$&$+0.35318016$\\
\bottomrule\end{tabular}
\end{center}
\textbf{Exact conversion criterion.}
For an integer $s$ in seconds, the numerical value in Tau is
$25s/(16\cdot49\,307\,697)$. Since $49\,307\,697$ is coprime to ten,
Section 2 gives a finite Tau record if and only if $49\,307\,697$ divides
$s$. The least such positive duration is $1.5625$ Tau. Keeping integer
seconds as the source avoids losing information during display.
\clearpage
\section{Financial quotations and Bitcoin}
\subsection{Dimensioned records}
Use distinct fields for numerical value, unit, admissible step, and rounding
policy. For a price also specify the quoted pair, source and observation
time if it represents market data. All prices here are hypothetical.
A price in USD/BTC times a quantity in BTC yields a value in USD.
Addition requires matching dimensions and units or explicit conversion.

\begin{center}
\begin{tabular}{lll}\toprule
Example & Indexed amount & Engineering form\\\midrule
45\,500 EUR &\code{045E+3 500E+0}&\code{45.5E+3}\\
1\,250\,000 &\code{001E+6 250E+3}&\code{1.25E+6}\\
350 milliards (FR)&\code{350E+9}&\code{350E+9}\\
2.4 billions (FR)&\code{002E+12 400E+9}&\code{2.4E+12}\\
8.75 trillions (FR)&\code{008E+18 750E+15}&\code{8.75E+18}\\
\bottomrule\end{tabular}
\end{center}
The equivalent scientific strings \code{4.55E+4} and \code{3.5E+11}
are outside the strict engineering grammar. A reference price of
$10^5$ is \code{100E+3}. If quoting relative to a reference $P_0$,
store it separately and distinguish $P/P_0$ from $(P-P_0)/P_0$.

\subsection{Intermediate levels and a settlement test}
Between $B^{k+1}$ and $B^k$, the two intervening decade weights are
$100B^k$ and $10B^k$. Each coefficient has a unique internal decomposition
$c_k=100h+10t+u$ with $h,t,u$ ordinary decimal digits. A hierarchy of
display steps therefore requires no new block type.

\begin{center}\small
\begin{tabular}{llll}\toprule
BTC exponent & Indexed step & Satoshis & Display interpretation\\\midrule
$0$&\code{001E+0}&100\,000\,000&one BTC\\
$-1,-2,-3$&\code{100E-3}, \code{010E-3}, \code{001E-3}&$10^7,10^6,10^5$&milli-block\\
$-4,-5,-6$&\code{100E-6}, \code{010E-6}, \code{001E-6}&$10^4,10^3,10^2$&micro-block\\
$-7,-8,-9$&\code{100E-9}, \code{010E-9}, \code{001E-9}&$10,1,1/10$&nano-block\\
\bottomrule\end{tabular}
\end{center}
Bitcoin Core counts $10^8$ satoshis per BTC \cite{btc}. On this grid a
canonical amount is an integer number of satoshis exactly when all blocks
below $k=-3$ vanish and $10\mid c_{-3}$, with omitted digits zero.
Indeed the lower tail is strictly smaller than $10^{-9}$ BTC. Multiplying
by $10^9$ must give an integer divisible by ten, forcing both conditions.
This is a denomination test only. Transaction policy and monetary range
checks are separate.

\subsection{Worked trade}
Take a hypothetical price of \code{104E+3 280E+0 750E-3} USD/BTC
and a quantity of \code{012E-3 345E-6 670E-9} BTC, or 1\,234\,567 satoshis.
The exact product in USD is \[104280.75\times0.01234567=1287.4157268525.\]
Its indexed form is \code{001E+3 287E+0 415E-3 726E-6 852E-9 500E-12}.
A single nearest-cent rounding gives 128\,742 cents, with signed error
$+0.0042731475$ USD. No fees or spread are included.
\clearpage
\section{Cognitive ergonomics and limitations}
Consider \code{0.00045} and \code{0.0045}. The first becomes
\code{450E-6} and the second \code{004E-3 500E-6}. The change is visible
in the exponents and the number of blocks. A reader must still distinguish
signs and letter case. Indexed text can be longer than a decimal, and an
omitted block can remain syntactically valid. A zero omitted from a measured
quantity can erase a statement of resolution. For example, 1.20 and 1.2
have the same record. Report an instrument step and uncertainty separately.

\textbf{Proposed study.}
Use a randomized, counterbalanced within-person comparison of localized
decimal, engineering and indexed displays. Recruit readers accustomed to
point and comma conventions. Match underlying magnitudes and density,
balance training, avoid repeating a value within a participant, and test
transcription and magnitude comparison separately. Predefine the primary
outcome as the fraction of transcription trials with an incorrect value.
Report missing responses, errors by factors of ten and one thousand,
reading time and confidence intervals. Model participant and item effects
and analyze language interactions. Evaluate the check field in a separate
condition. No participants or behavioral measurements are reported here.

\textbf{Reproducibility.}
The archived preprint is available on \href{https://doi.org/10.5281/zenodo.25119601}{Zenodo (DOI 10.5281/zenodo.25119601)}.
The \href{https://github.com/ivan-fr/tau-1000}{Tau-1000 repository} provides Lean proofs, Julia checks and a Python
reference implementation. The \href{https://ivan-fr.github.io/tau-1000/}{interactive site} illustrates the notation.
The Python implementation uses integers and rational numbers.
It checks both form conversions, direct column operations against a rational
oracle, the window test over $78\cdot999$ exchange differences and the
unit-grid examples. The implementation limits $|k|$ to 4096. This is a
resource policy rather than a mathematical bound.

\section{Conclusion}
Explicit indices allow a reader or parser to recover a scale without an
implicit radix position. The finite-window residue gives a precise guarantee
under a restricted error model. The two applications show why exact decimal
encoding and exact unit conversion are distinct requirements. Further work
should measure the costs of longer strings and the benefit of local labels.

\textbf{Disclosure.} The author proposed the notation and applications.
ChatGPT assisted with formalization, implementation and writing. This
preprint has not been independently peer reviewed.


\begingroup\small
\begin{thebibliography}{9}\setlength{\itemsep}{1pt}
\bibitem{scales} Government of Canada, Translation Bureau.
\href{https://nos-langues.canada.ca/fr/cles-de-la-redaction/billion}{Billion, Clés de la rédaction}.
\bibitem{marker} CGPM (2003).
\href{https://www.bipm.org/en/committees/cg/cgpm/22-2003/resolution-10}{Resolution 10, Symbol for the decimal marker}.
\bibitem{postgres} PostgreSQL Global Development Group.
\href{https://www.postgresql.org/docs/11/datatype-numeric.html}{Numeric types, Section 8.1}.
\bibitem{java} Oracle.
\href{https://docs.oracle.com/en/java/javase/26/docs/api/java.base/java/math/BigDecimal.html}{BigDecimal, Java SE 26}.
\bibitem{si} BIPM.
\href{https://www.bipm.org/en/measurement-units/si-prefixes}{The International System of Units, prefixes}.
\bibitem{checks} ISO/IEC.
\href{https://www.iso.org/standard/31531.html}{7064, Check character systems}.
\bibitem{binary} Python Software Foundation.
\href{https://docs.python.org/3/tutorial/floatingpoint.html}{Floating-point arithmetic, issues and limitations}.
\bibitem{year} US Naval Observatory.
\href{https://aa.usno.navy.mil/faq/leap_years}{Leap years and the tropical year}.
\bibitem{btc} Bitcoin Core.
\href{https://github.com/bitcoin/bitcoin/blob/master/src/consensus/amount.h}{Amount definitions, consensus/amount.h}.
\end{thebibliography}\endgroup
\end{document}